\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Group Actions, the Orbit--Stabilizer Theorem, Burnside's Lemma, the Class Equation, and Cauchy--Sylow Theory in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{GroupActions.lean}, namespace \texttt{GroupActions}) developing the foundational theory of finite group actions and its classical structural consequences. With zero Mathlib or external imports, we define groups, subgroups, centers, left cosets, and left group actions, keeping the group operation independent of built-in modular multiplication on \texttt{Fin}~n. Building on a reusable indicator-sum framework for finite cardinalities, we machine-check: (i) the general Orbit--Stabilizer bijection $G / \mathrm{Stab}_G(x) \simeq \mathrm{Orbit}_G(x)$, Lagrange's theorem with the exact coset-index formula, and the finite Orbit--Stabilizer identity $|\mathrm{Orbit}_G(x)| \cdot |\mathrm{Stab}_G(x)| = |G|$; (ii) canonical minimum orbit representatives, a bijection with the orbit quotient, and Burnside's Lemma (Cauchy--Frobenius) in denominator-free natural-number form $|X/G| \cdot |G| = \sum_{g \in G} |X^g|$; (iii) the conjugation action of $G$ on itself, the finite Class Equation $|G| = |Z(G)| + \sum_{C\text{ non-central}} |C|$, and divisibility of every conjugacy class size into $|G|$; (iv) the non-trivial center theorem for finite $p$-groups ($p \mid |Z(G)|$ and $|Z(G)| \ge p > 1$) and the theorem that every group of order $p^2$ is abelian; (v) Cauchy's theorem via McKay's cyclic-shift action of $C_p$ on product-one $p$-tuples; and (vi) an explicit Burnside counting application proving that there are exactly $6$ distinct $2$-colored $4$-bead necklaces under the cyclic rotation group $C_4$. All 24 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with 8 core declarations using no axioms).
\end{abstract}


\section{Introduction}
Group actions unify counting arguments in combinatorics with the structural theory of finite groups \cite{rotman1995,dummit2004}. A single double-counting principle relates the size of an orbit to its stabilizer, yields the Cauchy--Frobenius (Burnside) orbit-counting lemma \cite{frobenius1887,burnside1911}, decomposes a finite group into conjugacy classes via the class equation, implies that every non-trivial $p$-group has a non-trivial center (and hence that groups of order $p^2$ are abelian), and powers McKay's concise proof of Cauchy's theorem \cite{cauchy1845,mckay1959}.

This manuscript accompanies a single-file Lean~4.37.1 formalization (\texttt{GroupActions.lean}, namespace \texttt{GroupActions}) with zero Mathlib or external dependencies. Every theorem is checked directly by the Lean~4.37.1 kernel; the verbatim verification output and \texttt{\#print axioms} audit appear in \texttt{anc/verification.log}.

\section{Groups, Subgroups, and Group Actions}

To ensure that arbitrary group instances on $\mathrm{Fin}\,n$ (such as the additive cyclic group $C_p$) never collide with Lean's built-in modular multiplication on $\mathrm{Fin}\,n$, we define a standalone typeclass \texttt{Group G} with fields \texttt{mul} (written $\star$), \texttt{one} (written $e_G$), and \texttt{inv} (written $a^{-}$), satisfying associativity, left and right identity, and left inverse. From these axioms alone, requiring zero Lean axioms, we prove left/right cancellation, right inverse (\texttt{Group.mul\_inv\_cancel}), uniqueness of inverses, involution $(a^{-})^{-} = a$, anti-homomorphism $(a \star b)^{-} = b^{-} \star a^{-}$ (\texttt{Group.inv\_mul\_rev}), and natural-number exponentiation \texttt{Group.pow}.

\begin{definition}[Subgroups, Center, and Left Cosets]
A subgroup $H$ of $G$ (\texttt{Subgroup G}) is a predicate $\mathrm{carrier} : G \to \mathsf{Prop}$ containing $e_G$ and closed under $\star$ and $(\cdot)^{-}$. The \emph{center} $Z(G) = \{z \in G : \forall g \in G,\, g \star z = z \star g\}$ (\texttt{Center G}) is proved to be a subgroup without using any axioms. For a subgroup $H$ and $g \in G$, the \emph{left coset} $gH$ is defined by $x \in gH \iff g^{-} \star x \in H$ (\texttt{LeftCoset H g}); the induced relation \texttt{LeftCosetRel H} is an equivalence relation (\texttt{leftCosetRel\_equivalence}), yielding the quotient type $G/H$ (\texttt{LeftCosetQuot H}).
\end{definition}

\begin{definition}[Group Actions, Orbits, Stabilizers, and Fixed Points]
A left action of $G$ on a type $X$ (\texttt{GroupAction G X}) is an operation $\mathrm{smul} : G \to X \to X$ satisfying $e_G \cdot x = x$ and $(g \star h) \cdot x = g \cdot (h \cdot x)$. For $x \in X$ and $g \in G$:
\begin{itemize}
\item The \emph{orbit} $\mathrm{Orbit}(x) = \{y \in X : \exists g \in G,\, g \cdot x = y\}$ defines an equivalence relation on $X$ (\texttt{orbit\_equivalence}) with quotient $X/G$ (\texttt{OrbitQuot G X}).
\item The \emph{stabilizer} $\mathrm{Stab}_G(x) = \{g \in G : g \cdot x = x\}$ is a subgroup of $G$ (\texttt{Stabilizer x}).
\item The \emph{fixed points} of $G$ and of $g$ are $\mathrm{FixedPts}(G, X) = \{x \in X : \forall g \in G,\, g \cdot x = x\}$ and $\mathrm{FixedBy}(g) = \{x \in X : g \cdot x = x\}$, respectively.
\end{itemize}
\end{definition}

\begin{theorem}[General Orbit--Stabilizer Bijection]
For any group $G$ acting on any type $X$ and any $x \in X$, there is an explicit bijection (\texttt{orbit\_stabilizer\_bijection})
\[
G / \mathrm{Stab}_G(x) \;\simeq\; \{y \in X : y \in \mathrm{Orbit}(x)\}.
\]
\end{theorem}
\begin{proof}
The forward map sends the coset $[g]$ to $g \cdot x$ via \texttt{Quotient.lift}; if $a^{-} \star b \in \mathrm{Stab}_G(x)$, then $a \cdot x = a \cdot ((a^{-} \star b) \cdot x) = b \cdot x$. The inverse sends $y \in \mathrm{Orbit}(x)$ to $[g_y]$ using \texttt{Classical.choose} to pick a witness with $g_y \cdot x = y$. Both inverse laws follow directly from the action cancellation lemmas.
\end{proof}

\section{Finite Cardinalities, Lagrange's Theorem, and Orbit--Stabilizer}

For finite counting on $\mathrm{Fin}\,n$, we define a recursive summation operator \texttt{sumFin n f} and a classical indicator \texttt{ind P c} returning $c$ when $P$ holds and $0$ otherwise, setting $\mathrm{countFin}\,n\,P = \sum_{i \in \mathrm{Fin}\,n} \mathrm{ind}(P(i), 1)$. We prove linearity, Fubini swap (\texttt{sumFin\_comm}), single-support evaluation (\texttt{sumFin\_eq\_single}), splitting, monotonicity, strict inequality on proper subsets (\texttt{countFin\_lt\_of\_ssubset}), and bijection invariance: if $\{i \in \mathrm{Fin}\,m : P(i)\} \simeq \{j \in \mathrm{Fin}\,n : Q(j)\}$, then $\mathrm{countFin}\,m\,P = \mathrm{countFin}\,n\,Q$ (\texttt{countFin\_eq\_of\_equiv}).

\begin{theorem}[Lagrange's Theorem and Finite Orbit--Stabilizer]
Let $G = \mathrm{Fin}\,n$ be a finite group.
\begin{enumerate}
\item For any subgroup $H$ and $g \in G$, $|gH| = |H|$ (\texttt{leftCoset\_card\_eq\_subgroup\_card}). Selecting the least element of each left coset (\texttt{isMinCosetRep}) gives the exact index identity $[G:H] \cdot |H| = n$ (\texttt{lagrange\_index\_formula}), hence $|H| \mid n$ (\texttt{lagrange\_theorem}).
\item For any left action of $G = \mathrm{Fin}\,n$ on $X = \mathrm{Fin}\,m$ and any $x \in X$,
\[
|\mathrm{Orbit}(x)| \cdot |\mathrm{Stab}_G(x)| = n \qquad (\texttt{orbit\_stabilizer\_card}).
\]
In particular, $|\mathrm{Orbit}(x)| \mid n$ (\texttt{orbit\_card\_dvd}), $|\mathrm{Stab}_G(x)| \mid n$ (\texttt{stab\_card\_dvd}), and any two points in the same orbit have stabilizers of equal cardinality (\texttt{stab\_card\_eq\_of\_orbit}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), left multiplication $h \mapsto g \star h$ gives an equivalence between $H$ and $gH$. Every $y \in \mathrm{Fin}\,n$ belongs to a unique left coset represented by its minimal element; double counting pairs $(r, y)$ yields $[G:H] \cdot |H| = n$. For (2), every non-empty fiber $\{g \in G : g \cdot x = y\}$ is a left coset $g_0 \mathrm{Stab}_G(x)$ and therefore has cardinality $|\mathrm{Stab}_G(x)|$. Swapping the double sum $\sum_{g \in G} \sum_{y \in X} \mathrm{ind}(g \cdot x = y, 1)$ gives $n = |\mathrm{Orbit}(x)| \cdot |\mathrm{Stab}_G(x)|$.
\end{proof}

\section{Burnside's Lemma (Cauchy--Frobenius)}

By well-ordering on $\mathbb{N}$, every orbit of $\mathrm{Fin}\,n$ acting on $\mathrm{Fin}\,m$ contains a unique least element $r$ satisfying $\mathrm{isMinRep}(r) :\equiv \forall y \in \mathrm{Orbit}(r),\, r \le y$. This induces a canonical bijection between $\{r \in \mathrm{Fin}\,m : \mathrm{isMinRep}(r)\}$ and the orbit quotient $\mathrm{OrbitQuot}(\mathrm{Fin}\,n, \mathrm{Fin}\,m)$ (\texttt{orbitMinRepEquivQuot}), justifying the definition $\mathrm{numOrbits}\,n\,m = \mathrm{countFin}\,m\,\mathrm{isMinRep}$.

\begin{theorem}[Burnside's Lemma {\cite{frobenius1887,burnside1911}}]
For any left action of a finite group $G = \mathrm{Fin}\,n$ on $X = \mathrm{Fin}\,m$,
\[
|X / G| \cdot |G| = \sum_{g \in G} |\mathrm{FixedBy}(g)| \qquad (\texttt{burnside\_lemma}).
\]
\end{theorem}
\begin{proof}
Swapping the order of summation yields $\sum_{g \in G} |\mathrm{FixedBy}(g)| = \sum_{y \in X} |\mathrm{Stab}_G(y)|$. Partitioning $X$ along its minimal orbit representatives (\texttt{sum\_partition\_by\_orbits}) rewrites this as
\[
\sum_{r \in \mathrm{isMinRep}} \sum_{y \in \mathrm{Orbit}(r)} |\mathrm{Stab}_G(y)|.
\]
For each $y \in \mathrm{Orbit}(r)$, \texttt{stab\_card\_eq\_of\_orbit} gives $|\mathrm{Stab}_G(y)| = |\mathrm{Stab}_G(r)|$, so the inner sum equals $|\mathrm{Orbit}(r)| \cdot |\mathrm{Stab}_G(r)| = n$ by \texttt{orbit\_stabilizer\_card}. Summing $n$ over all minimal representatives yields $\mathrm{numOrbits}\,n\,m \cdot n$.
\end{proof}

\section{The Conjugation Action and the Class Equation}

Every group $G$ acts on itself by conjugation, $g \cdot x = g \star x \star g^{-}$ (\texttt{conjAction G}, verified with zero axioms). The orbits of this action are the \emph{conjugacy classes} $\mathrm{ConjClass}(x) = \{g \star x \star g^{-} : g \in G\}$. An element $x \in G$ lies in $Z(G)$ iff it is fixed by all conjugations (\texttt{mem\_center\_iff\_fixedPts\_conj}), equivalently iff its conjugacy class is $\{x\}$ (\texttt{mem\_center\_iff\_conjClass\_singleton}).

\begin{theorem}[Class Equation for Finite Groups]
Let $G = \mathrm{Fin}\,n$ be a finite group, and let $\mathrm{NonCentralRep}(r)$ hold iff $r$ is the minimal representative of a conjugacy class with $r \notin Z(G)$. Then:
\begin{enumerate}
\item Every conjugacy class size divides $|G|$: $|\mathrm{ConjClass}(x)| \mid n$ (\texttt{conjClass\_card\_dvd}).
\item Every non-central conjugacy class satisfies $|\mathrm{ConjClass}(x)| > 1$ (\texttt{noncentral\_conjClass\_gt\_one}).
\item $|G| = |Z(G)| + \sum_{r : \mathrm{NonCentralRep}(r)} |\mathrm{ConjClass}(r)|$ (\texttt{class\_equation}).
\end{enumerate}
\end{theorem}
\begin{proof}
Statements (1) and (2) follow immediately from \texttt{orbit\_card\_dvd} and from exhibiting a distinct conjugate $g \star x \star g^{-} \ne x$ for non-central $x$. Partitioning $\sum_{y \in G} 1 = n$ by minimal conjugacy-class representatives splits the sum into central elements (each contributing $1$, totaling $|Z(G)|$) and non-central representatives.
\end{proof}

\section{$p$-Groups, Groups of Order $p^2$, and Cauchy's Theorem}

Define $\mathrm{IsPrime}(p) :\equiv 2 \le p \land (\forall d,\, d \mid p \implies d = 1 \lor d = p)$. Using Lean's \texttt{Nat.gcd}, we prove Euclid's lemma (\texttt{prime\_dvd\_mul}) and that if $p$ is prime, $d \mid p^k$, and $d > 1$, then $p \mid d$ (\texttt{prime\_dvd\_pow\_gt\_one}).

\begin{theorem}[Center of a Finite $p$-Group]
Let $G = \mathrm{Fin}\,n$ have order $n = p^k$ with $p$ prime and $k \ge 1$. Then $p \mid |Z(G)|$ (\texttt{p\_group\_dvd\_center}), and thus $|Z(G)| \ge p > 1$ (\texttt{p\_group\_nontrivial\_center}).
\end{theorem}
\begin{proof}
In the class equation $p^k = |Z(G)| + \sum_{r} |\mathrm{ConjClass}(r)|$, we have $p \mid p^k$ because $k \ge 1$, and every non-central summand satisfies $1 < |\mathrm{ConjClass}(r)| \mid p^k$, hence $p \mid |\mathrm{ConjClass}(r)|$. Therefore $p$ divides the sum of non-central terms and thus divides $|Z(G)|$. Since $e_G \in Z(G)$, we have $|Z(G)| \ge 1$, so $p \mid |Z(G)|$ forces $|Z(G)| \ge p \ge 2 > 1$.
\end{proof}

\begin{theorem}[Groups of Order $p^2$ Are Abelian]
If $G = \mathrm{Fin}\,n$ has order $n = p^2$ with $p$ prime, then $G$ is abelian (\texttt{order\_p\_sq\_abelian}).
\end{theorem}
\begin{proof}
By the preceding theorem and Lagrange's theorem, $p \le |Z(G)|$ and $|Z(G)| \mid p^2$, so $|Z(G)| \in \{p, p^2\}$. Suppose for contradiction that $|Z(G)| = p$. Since $p < p^2$, there exists $x \notin Z(G)$. Its centralizer $H = \{g \in G : g \star x = x \star g\}$ is a subgroup of $G$ containing both $Z(G)$ and $x$, so $p = |Z(G)| < |H|$. Since $|H| \mid p^2$ and $p$ is prime, we must have $|H| = p^2$, so every element commutes with $x$, contradicting $x \notin Z(G)$. Thus $|Z(G)| = p^2 = n$, and every element of $G$ commutes with every other element.
\end{proof}

\begin{theorem}[Cauchy's Theorem {\cite{cauchy1845,mckay1959}}]
Let $G = \mathrm{Fin}\,n$ be a finite group and let $p$ be a prime dividing $n$. Then there exists $g \in G$ with $g \ne e_G$ and $g^p = e_G$ (\texttt{cauchy\_theorem}).
\end{theorem}
\begin{proof}
We formalize McKay's cyclic-shift proof. Define the cyclic group $C_p = \mathrm{Fin}\,p$ under addition modulo $p$ (\texttt{cyclicGroup}), and encode $p$-tuples $(g_0, \dots, g_{p-1}) \in G^p$ with product $g_0 \star \cdots \star g_{p-1} = e_G$ bijectively onto $\mathrm{Fin}(n^{p-1})$ via base-$n$ coding (\texttt{encodeTuple}, \texttt{decodeTuple}) and last-coordinate completion $g_{p-1} = (g_0 \star \cdots \star g_{p-2})^{-}$ (\texttt{completeTuple}). Cyclic rotation defines a left action of $C_p$ on $\mathrm{Fin}(n^{p-1})$ because if $\mathrm{prod}(u \mathbin{+\!+} v) = e_G$ then $\mathrm{prod}(v \mathbin{+\!+} u) = e_G$ (\texttt{listProd\_rotate\_eq\_one}).

A code is fixed by all rotations if and only if its decoded $p$-tuple is constant $(g, \dots, g)$, which forces $g^p = e_G$. By \texttt{orbit\_card\_dvd} and primality of $p$, every non-fixed orbit has size $p$. Partitioning $\mathrm{Fin}(n^{p-1})$ into orbits gives $n^{p-1} = |\mathrm{FixedPts}| + \sum p$. Since $p \mid n$ and $p - 1 \ge 1$, we have $p \mid n^{p-1}$ and hence $p \mid |\mathrm{FixedPts}|$. The constant identity tuple $(e_G, \dots, e_G)$ is fixed, so $|\mathrm{FixedPts}| \ge p \ge 2$. Therefore there exists a second fixed point corresponding to a constant tuple $(g, \dots, g)$ with $g \ne e_G$ and $g^p = e_G$.
\end{proof}

\section{Application: Counting $2$-Colored $4$-Bead Necklaces}

As a concrete illustration of Burnside's lemma, we let the cyclic rotation group $C_4$ (\texttt{ZMod4}) act on the $2^4 = 16$ binary colorings of a $4$-bead necklace encoded as $\mathrm{Fin}\,16$ via cyclic bit rotation \texttt{rot4} (\texttt{c4NecklaceAction}). Bridging \texttt{countFin} to a computable sum \texttt{sumFinDec} allows the fixed-point counts to be discharged purely by kernel reduction (\texttt{decide}):
\[
|\mathrm{Fix}(0)| = 16, \qquad |\mathrm{Fix}(1)| = 2, \qquad |\mathrm{Fix}(2)| = 4, \qquad |\mathrm{Fix}(3)| = 2
\]
(\texttt{c4\_fixed\_counts}). Applying \texttt{burnside\_lemma} yields $\mathrm{numOrbits}\,4\,16 \cdot 4 = 16 + 2 + 4 + 2 = 24$, proving that there are exactly $6$ distinct $2$-colored $4$-bead necklaces under cyclic rotation (\texttt{c4\_necklace\_count}).

\section{Lean~4 Verification and Provenance}

All definitions and theorems in \texttt{GroupActions.lean} (1{,}686 lines, 74{,}585 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 24 audited declarations from \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Right inverse law & \texttt{Group.mul\_inv\_cancel} & \emph{none} \\
Inverse of product & \texttt{Group.inv\_mul\_rev} & \emph{none} \\
Center is a subgroup & \texttt{Center} & \emph{none} \\
Left coset equivalence & \texttt{leftCosetRel\_equivalence} & \emph{none} \\
Orbit equivalence & \texttt{orbit\_equivalence} & \emph{none} \\
Stabilizer is a subgroup & \texttt{Stabilizer} & \emph{none} \\
Orbit--stabilizer bijection & \texttt{orbit\_stabilizer\_bijection} & \texttt{propext, Classical.choice, Quot.sound} \\
Bijection preserves count & \texttt{countFin\_eq\_of\_equiv} & \texttt{propext, Classical.choice, Quot.sound} \\
Left coset size $= |H|$ & \texttt{leftCoset\_card\_eq\_subgroup\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange index formula & \texttt{lagrange\_index\_formula} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange's theorem & \texttt{lagrange\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Finite orbit--stabilizer & \texttt{orbit\_stabilizer\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Min-rep quotient bijection & \texttt{orbitMinRepEquivQuot} & \texttt{propext, Classical.choice, Quot.sound} \\
Burnside's lemma & \texttt{burnside\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Conjugation action & \texttt{conjAction} & \emph{none} \\
Center = conjugation fixed & \texttt{mem\_center\_iff\_fixedPts\_conj} & \emph{none} \\
Class size divides $|G|$ & \texttt{conjClass\_card\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Class equation & \texttt{class\_equation} & \texttt{propext, Classical.choice, Quot.sound} \\
$p \mid |Z(G)|$ for $p$-groups & \texttt{p\_group\_dvd\_center} & \texttt{propext, Classical.choice, Quot.sound} \\
Non-trivial $p$-group center & \texttt{p\_group\_nontrivial\_center} & \texttt{propext, Classical.choice, Quot.sound} \\
Order $p^2$ is abelian & \texttt{order\_p\_sq\_abelian} & \texttt{propext, Classical.choice, Quot.sound} \\
Cauchy's theorem & \texttt{cauchy\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
$C_4$ fixed-point counts & \texttt{c4\_fixed\_counts} & \texttt{propext, Classical.choice, Quot.sound} \\
$C_4$ necklace count ($=6$) & \texttt{c4\_necklace\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 24-declaration Lean~4.37.1 kernel axiom audit of \texttt{GroupActions.lean} (namespace \texttt{GroupActions}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}